\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\st}{\operatorname{st}}
\newcommand{\en}{\operatorname{en}}
\begin{document}
\title[A shape of maximal degree $150$ in the plane Jacobian problem]{A shape of maximal degree $150$ in the plane Jacobian problem:\\ the point $(18/5,8)$ is not a regular corner}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\thanks{ORCID: 0009-0009-1526-1178}
\date{20 November 2026}
\begin{abstract}
In the list of Guccione, Guccione, Horruitiner and Valqui of the possible shapes of a
counterexample to the plane Jacobian conjecture with degrees at most $150$, one shape of
maximal degree $150$ consists of the standard $(3,2)$-pairs whose chain of corners is
$(10,40)$, $(18/5,8)$, $(8/5,3)$. We show that $(18/5,8)$ is not a regular corner of any
$(3,2)$-pair in $K[x^{\pm1/5},y]$; hence, by a theorem of the four authors, no such pair
exists. As in the note \cite{N4} on the degree pair $(126,84)$, the proof of the theorem uses
only results of Guccione--Guccione--Valqui, applied to every root of the edge polynomial,
together with elementary arithmetic, which is reproduced by an ancillary script. The argument has not yet been
examined by specialists.
\end{abstract}
\maketitle

\section{Statement}
Throughout, $K$ is an algebraically closed field of characteristic zero, $L^{(l)}=K[x^{\pm1/l},y]$,
$[P,Q]=P_xQ_y-P_yQ_x$ and $(m,n)=(3,2)$. We use the notation of \cite{GGV1}: $v_{\rho,\sigma}$,
$\ell_{\rho,\sigma}$, $\st_{\rho,\sigma}$, $\en_{\rho,\sigma}$; the interval of directions
$I=\,](1,-1),(1,0)]$; \emph{$(m,n)$-pairs} in $L^{(l)}$ and their \emph{regular corners}
\cite[Definitions 4.3 and 5.5]{GGV1}. For a regular corner $((a/l,b),(\rho,\sigma))$ of $(P,Q)$
we write $\ell_{\rho,\sigma}(P)=x^{k/l}p(z)$ with $z:=x^{-\sigma/\rho}y$, and we distinguish, as in
\cite[Section 5, before Remark 5.9]{GGV1}: Case I, $[\ell_{\rho,\sigma}(P),\ell_{\rho,\sigma}(Q)]\ne0$;
Case II, the bracket vanishes and $p$ has at least two distinct linear factors, the factor
$z$ included (this is how we read the condition $\#\operatorname{factors}(p)>1$ of
\cite{GGV1}); Case III, the bracket vanishes and $p=\alpha(z-\beta)^r$ with $\beta\ne0$. One always has
$v_{1,-1}(\st_{\rho,\sigma}(P))\ne0$ (loc.\ cit., by \cite[Theorem 2.6(4)]{GGV1}); Case II is called II.a) if this number is
negative and II.b) if it is positive.

\begin{theorem}\label{main}
No $(3,2)$-pair in $L^{(5)}$ has a regular corner at the point $(18/5,8)$.
\end{theorem}
\begin{corollary}\label{cor}
There is no standard $(3,2)$-pair $(P,Q)$ whose chain of corners, in the sense of
\cite[Theorem 2.20]{GGV4}, contains $A_i=(18/5,8)$ with $l_i=5$. In particular the shape with
chain $(10,40)$, $(18/5,8)$, $(8/5,3)$ and maximal degree $150$ of \cite[Section 6]{GGV4} does
not occur.
\end{corollary}
\begin{proof}
By items (3) and (6) (or (9)) of \cite[Theorem 2.20]{GGV4}, $(A_i,(\rho_i,\sigma_i))$ is a regular
corner of the $(3,2)$-pair $(P_i,Q_i)$ in $L^{(l_i)}$, which contradicts Theorem~\ref{main}
when $l_i=5$. For the chain $(10,40)$, $(18/5,8)$, $(8/5,3)$, which is $(A_0,A_1,A_2)$ in the
notation of that theorem: $l_0=1$, and the corner $(A_0,(\rho_0,\sigma_0))$ is of Case II
(item (6)). In Case II.a) item (7) gives $l_1=1$, hence $A_1\in\mathbb Z\times\mathbb N_0$,
which is false; so we are in Case II.b) and item (8) applies: $A_1$ lies on the line of direction $(-\sigma_0/\rho_0,1)$ through
$(k_0/m,0)$, and so does $A_0=\frac1m\en_{\rho_0,\sigma_0}(P)$. Since $A_0-A_1=(32/5,32)$, we
get $(\rho_0,\sigma_0)=(5,-1)$ and $l_1=\operatorname{lcm}(5,1)=5$.
\end{proof}
\begin{remark}
If $(P,Q)$ is a $(2,3)$-pair with a regular corner, then $(Q,P)$ is a $(3,2)$-pair with the
same regular corner \cite[Definition 4.3, Proposition 4.6(2),(3), Corollary 5.7(2),(3)]{GGV1};
so Theorem~\ref{main} also holds for $(2,3)$-pairs. The list of \cite[Section 6]{GGV4} gives
only one of the two orders of $(m,n)$; for the same chain with $(m,n)=(2,3)$, of degrees
$(100,150)$, \cite[Theorem 2.20]{GGV4} gives $(2,3)$-pairs $(P_i,Q_i)$ in $L^{(5)}$ with a
regular corner at $(18/5,8)$, which is excluded in the same way.
\end{remark}

\section{The tools}
We use the following statements, for an $(m,n)$-pair $(P,Q)$ in $L^{(l)}$ and a regular corner
$((a/l,b),(\rho,\sigma))$.
\begin{enumerate}[label=(T\arabic*),leftmargin=3em]
\item\label{T1} \cite[Proposition 5.19]{GGV1}: the point $(a/l,b)$ is the first entry of a regular
corner of Case I or of Case II of a (possibly different) $(m,n)$-pair in $L^{(l)}$; in Case I,
$l-a/b>1$; in Case II, $\gcd(a,b)>1$. The directions of these corners are not larger than
$(\rho,\sigma)$ (proof of that proposition, which uses \cite[Proposition 5.17(3)]{GGV1}).
\item\label{T2} Case I. By \cite[Proposition 1.13]{GGV1},
$v_{\rho,\sigma}(P)+v_{\rho,\sigma}(Q)=\rho+\sigma$; moreover $\en_{\rho,\sigma}(P)=m(a/l,b)$ by
definition and $\en_{\rho,\sigma}(P)=\frac mn\en_{\rho,\sigma}(Q)$ \cite[Corollary 5.7(2)]{GGV1}.
Hence
\begin{equation}\label{dirI}
m\Bigl(\frac al\rho+b\sigma\Bigr)=\frac{m}{m+n}(\rho+\sigma),
\end{equation}
which determines $(\rho,\sigma)$, and $v_{\rho,\sigma}(P)=\frac{m}{m+n}(\rho+\sigma)$,
$v_{\rho,\sigma}(Q)=\frac{n}{m+n}(\rho+\sigma)$. By \cite[Proposition 5.13]{GGV1}, either
$\frac1m\st_{\rho,\sigma}(P)=(a'/l,0)$ with $a'\in\mathbb N$ (statement and proof), or
$\{\st_{\rho,\sigma}(P),\st_{\rho,\sigma}(Q)\}=\{(k/l,0),(1-k/l,1)\}$ with $k\in\mathbb N$.
\item\label{T3} Case II. By \cite[Proposition 5.14]{GGV1}, with $d:=\gcd(a,b)$,
$\bar a:=a/d$, $\bar b:=b/d$: $d>1$, and there is $\mu\in\mathbb N$ with $d\nmid\mu$,
$\mu\le l(bl-a)+1/\bar b$, such that $(\rho,\sigma)$ is the direction orthogonal to
$(\mu\bar a-l,\ \mu\bar bl-l)$; moreover $\rho/\gcd(\rho,l)\le b$. The point
$A':=\frac1m\st_{\rho,\sigma}(P)$ lies in $\frac1l\mathbb Z\times\mathbb N_0$ (proof of that
proposition), below $(a/l,b)$ on the line of direction $(-\sigma/\rho,1)$ through it, and
$v_{1,-1}(A')\ne0$ as recalled above. One has $\ell_{\rho,\sigma}(P)=\lambda R^m$ for a
$(\rho,\sigma)$-homogeneous $R\in L^{(l)}$ \cite[Remark 3.1 and Corollary 5.7]{GGV1}.
\item\label{T4} Case II.a). $(A',\operatorname{Pred}_P(\rho,\sigma))$ is a regular corner of
$(P,Q)$ \cite[Remark 5.11]{GGV1}.
\item\label{T5} Case II, roots. Let $\lambda\in K^\times$ be a root of $p$ of multiplicity
$m_\lambda$ with
\begin{equation}\label{thr}
m_\lambda\ \ge\ \frac ml\cdot\frac{a\rho+bl\sigma}{\rho+\sigma}.
\end{equation}
Then, with $l':=\operatorname{lcm}(\rho,l)$ and $\varphi(y):=y+\lambda x^{\sigma/\rho}$, the pair
$(\varphi P,\varphi Q)$ is an $(m,n)$-pair in $L^{(l')}$ with a regular corner at
$(\frac{k}{ml},0)+\frac{m_\lambda}{m}(-\frac\sigma\rho,1)$, of direction smaller than
$(\rho,\sigma)$ \cite[Proposition 5.18]{GGV1}.
\end{enumerate}
The use of \ref{T5} for a root other than the one continuing a chain, followed by \ref{T1}
and \ref{T2}, is modelled on the proof of \cite[Proposition 6.1]{GGV4}.

\section{Arithmetic}
In this section $(m,n)=(3,2)$. For a point $(a/l,b)$ we say that \emph{Case I is arithmetically
impossible} if, for the direction given by \eqref{dirI}, none of the starting points allowed
in \ref{T2} exists, and that \emph{Case II is arithmetically impossible below $(\rho_*,\sigma_*)$}
if no $\mu$ as in \ref{T3} gives a direction of $I$ smaller than $(\rho_*,\sigma_*)$. Put
\[
C_\mu:=\bigl(\tfrac25,0\bigr)+\mu\bigl(\tfrac25,1\bigr)=\Bigl(\frac{2+2\mu}{5},\,\mu\Bigr),\qquad 1\le\mu\le8 ,
\]
so that $C_8=(18/5,8)$.
\begin{lemma}\label{arith}
\begin{enumerate}[label=(\alph*),leftmargin=2.2em]\sloppy
\item At $(18/5,8)$, $l=5$: Case I is arithmetically impossible (direction $(39,-17)$); the
directions allowed in Case II are $(5,-2)$ and $(15,-4)$, and none of them is smaller than
$(5,-2)$.
\item At $C_1=(4/5,1)$, $l=5$: $l-a/b=1$ and $\gcd(4,1)=1$.
\item At $C_2=(6/5,2)$, $l=5$: Case I is arithmetically impossible (direction $(9,-5)$); the
only direction allowed in Case II below $(5,-2)$ is $(2,-1)$.
\item At $C_4=(10/5,4)$, $l=5$: Case I is arithmetically impossible (direction $(19,-9)$), and
so is Case II below $(5,-2)$.
\item At $C_5=(12/5,5)$ and $C_7=(16/5,7)$, $l=5$: Case I is arithmetically impossible
(directions $(24,-11)$ and $(34,-15)$), and $\gcd(12,5)=\gcd(16,7)=1$.
\item At $(7/10,1)$, $l=10$: Case I is arithmetically impossible (direction $(8,-5)$), and
$\gcd(7,1)=1$.
\item At $(14/5,5)$, $l=5$: Case I is arithmetically impossible (direction $(24,-13)$), and
$\gcd(14,5)=1$.
\end{enumerate}
\end{lemma}
\begin{proof}
Direct computation, checked by the ancillary script; for instance in (c), \eqref{dirI} reads
$(\frac65-\frac15)\rho+(2-\frac15)\sigma=0$, so $(\rho,\sigma)=(9,-5)$, $v(P)=\frac{12}5$,
$v(Q)=\frac85$, and $\frac95\cdot3a'=\frac{12}5$, $\frac95k=\frac85$, $\frac95k=\frac{12}5$ have
no integer solution.
\end{proof}
By \ref{T1}, \ref{T2}, \ref{T3} and Lemma~\ref{arith}:
\begin{equation}\label{dead}
\begin{minipage}{0.86\textwidth}
none of the points $C_1$, $C_5$, $C_7$, $(14/5,5)$ $(l=5)$ is the first entry of a regular
corner of a $(3,2)$-pair in $L^{(5)}$, and $C_4$ $(l=5)$ is not the first entry
of a regular corner of direction smaller than $(5,-2)$.
\end{minipage}
\end{equation}
\begin{lemma}\label{C2}
No $(3,2)$-pair in $L^{(5)}$ has a regular corner at $C_2=(6/5,2)$ of direction smaller than
$(5,-2)$.
\end{lemma}
\begin{proof}
By \ref{T1} and Lemma~\ref{arith}(c) there would be a $(3,2)$-pair $(P',Q')$ in $L^{(5)}$ with
a regular corner $(C_2,(2,-1))$ of Case II. Put $z:=x^{1/2}y$. The point $A'$ of \ref{T3}
is $C_2-h(1/2,1)$ with $h\in\{1,2\}$ and lies in $\frac15\mathbb Z\times\mathbb N_0$, so $h=2$
and $A'=(1/5,0)$. Thus $\ell_{2,-1}(P')=x^{3/5}p(z)$ with $\deg p=6$, $p(0)\ne0$. By \ref{T3},
$\ell_{2,-1}(P')=\lambda' R^3$ with $R=x^{1/5}r(z)\in L^{(5)}$, $\deg r=2$, $r(0)\ne0$; since
$x^{1/5}z^i=x^{(2+5i)/10}y^i$ lies in $L^{(5)}$ only for $i$ even, $r$ is a multiple of $z^2-c$
with $c\ne0$, and $p=\lambda'(z^2-c)^3$. A root $\lambda$ of $z^2=c$ has $m_\lambda=3$, and the
right-hand side of \eqref{thr} is $\frac35\cdot\frac{6\cdot2-2\cdot5}{1}=\frac65$. By
\ref{T5} some $(3,2)$-pair in $L^{(10)}$ has a regular corner at
$(\frac15,0)+(\frac12,1)=(7/10,1)$, which contradicts \ref{T1}, \ref{T2} and
Lemma~\ref{arith}(f).
\end{proof}

\section{Proof of Theorem~\ref{main}}
Assume that some $(3,2)$-pair in $L^{(5)}$ has a regular corner at $A_1:=(18/5,8)$. By \ref{T1}
and Lemma~\ref{arith}(a) there is a $(3,2)$-pair $(P,Q)$ in $L^{(5)}$ with a regular corner
$(A_1,(\rho,\sigma))$ of Case II, with $(\rho,\sigma)\in\{(5,-2),(15,-4)\}$. Let $A'$ be the
point of \ref{T3}.

\emph{The direction $(15,-4)$.} Here $A'=A_1-h(4/15,1)$ with $0<h\le8$, and
$A'\in\frac15\mathbb Z\times\mathbb N_0$ forces $h\in\{3,6\}$: $A'=(14/5,5)$ or $A'=(2,2)$.
The second is excluded by $v_{1,-1}(A')\ne0$. In the first, $v_{1,-1}(A')<0$, so we are in
Case II.a) and $(14/5,5)$ is the first entry of a regular corner by \ref{T4}, contrary to
\eqref{dead}.

\emph{The direction $(5,-2)$.} Put $z:=x^{2/5}y$. Now $A'=A_1-h(2/5,1)=C_{b'}$ with
$b'=8-h\in\{0,\dots,7\}$ (and $C_0:=(2/5,0)$). The line of the edge meets the first axis at
$(2/5,0)$, so $\ell_{5,-2}(P)=x^{6/5}p(z)$ with $p=z^{3b'}\tilde p(z)$, $\tilde p(0)\ne0$,
$\deg\tilde p=3(8-b')$. Since $\ell_{5,-2}(P)$ is a cube by \ref{T3},
\[
\tilde p(z)=\lambda'\prod_{i}(z-c_i)^{3\mu_i},\qquad c_i\in K^\times\text{ distinct},\quad
\mu_i\ge1,\quad \sum_i\mu_i=8-b' .
\]
The right-hand side of \eqref{thr} is $\frac35\cdot\frac{18\cdot5-8\cdot5\cdot2}{3}=2$, so every
root of $\tilde p$, of multiplicity $3\mu_i\ge3$, satisfies \eqref{thr}. A root with
$\mu_i=8$ would force $b'=0$ and $p=\lambda'(z-c_i)^{24}$, which has a single linear factor and
is not Case II; so $\mu_i\le7$. By \ref{T5}, for every
$i$ some $(3,2)$-pair in $L^{(5)}$ has a regular corner at $C_{\mu_i}$, of direction smaller
than $(5,-2)$. By \eqref{dead} and Lemma~\ref{C2}, $\mu_i\notin\{1,2,4,5,7\}$, so
$\mu_i\in\{3,6\}$ for every $i$. Then $8-b'\in\{3,6\}$, that is, $A'=C_5=(12/5,5)$ or
$A'=C_2=(6/5,2)$. In both cases $v_{1,-1}(A')<0$, so we are in Case II.a) and, by \ref{T4},
$A'$ is the first entry of a regular corner of $(P,Q)$ of direction smaller than $(5,-2)$.
This contradicts \eqref{dead} for $C_5$ and Lemma~\ref{C2} for $C_2$. \qed

\begin{remark}
The corner $C_3=(8/5,3)$, which ends the chain of \cite{GGV4}, passes the tests used here:
Case I is arithmetically possible there, with direction $(2,-1)$. The contradiction comes
from the other roots of the edge polynomial and from the starting point of the edge.
\end{remark}

\section{Scope}
\begin{itemize}[leftmargin=2em]
\item \textbf{Proved here, relative to the cited results:} Theorem~\ref{main} and
Corollary~\ref{cor}. The inputs are \ref{T1}--\ref{T5}, that is
\cite[Theorem 2.6(4), Remark 2.8, Definitions 4.3, 5.5, Propositions 1.13, 4.6, 5.13, 5.14,
5.17(3), 5.18, 5.19, Corollary 5.7, Remarks 3.1, 5.11, and the discussion of the cases before
Remark 5.9]{GGV1}, and \cite[Theorem 2.20]{GGV4} for the corollary. The reference
\cite{GGV4} is an arXiv preprint; of its Theorem 2.20 we use items (3), (6), (8), (9), and
item (7) only at the first corner, where $l_0=1$. Three of these inputs are
taken from proofs rather than statements, as indicated in Section 2: the monotonicity of
the directions in \ref{T1}, the integrality of $a'$ in \ref{T2}, and the lattice of $A'$ in
\ref{T3}.
\item \textbf{Verified by exact computation:} Lemma~\ref{arith} and the numerical values in
the proofs (ancillary file \texttt{verify\_150.py} in the folder \texttt{anc}; Python
standard library only).
\item \textbf{Not claimed:} a statement on the plane Jacobian conjecture itself, or on the
other shapes of \cite{GGV4}; a new bound on the degree of a counterexample (the published
one, \cite{GGHV22}, concerns degrees below $125$ and does not involve this shape). The
completeness of the list of \cite{GGV4} is not re-examined here.
\item The argument has been checked only by the author with AI assistance (Claude,
Anthropic); it has not been validated by professionals.
\end{itemize}

\end{document}